\documentclass[11pt,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype,booktabs,enumitem}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage{xcolor,eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage[colorlinks=true,urlcolor=blue,linkcolor=black,citecolor=black,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Small Two-Step Returns Force Graphical Zonotopes of Simple Unweighted Graphs Strictly Below the Cube's Isotropic Constant Without a Spectral Gap Assumption},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\theoremstyle{remark}

\numberwithin{equation}{section}
\makeatletter\renewcommand{\paragraph}{\@startsection{paragraph}{4}{0pt}{0.6\baselineskip}{-0.6em}{\normalfont\itshape}}\makeatother

\newcommand{\E}{\mathbb E}
\newcommand{\R}{\mathbb R}
\newcommand{\I}{\mathcal I}
\DeclareMathOperator{\Cov}{Cov}

\DeclareMathOperator{\tr}{tr}

\title[Cube inequality for graphical zonotopes]{Small Two-Step Returns Force Graphical Zonotopes of Simple Unweighted Graphs Strictly Below the Cube's Isotropic Constant Without a Spectral Gap Assumption}
\author{Dave Goel}

\begin{document}

\maketitle

\begin{center}
\vspace{-1.2\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25694195}{December 27, 2026, 18:25 UTC}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/SKFNT.KSHFQ}{mathpreprints.org/SKFNT.KSHFQ}
\end{center}
\vspace{0.5\baselineskip}

\begin{abstract}
We prove the sharp symmetric slicing bound for the graphical
zonotope of every connected simple unweighted graph with sufficiently small
maximum two-step return probability $\mu$. In particular this
includes every such graph of sufficiently large minimum degree,
without a size or spectral gap condition. In intrinsic dimension
$h$ we obtain $(\sqrt{12}L_Z)^{2h}\le\exp(-c/\sqrt\mu)$, where
$L_Z$ is the isotropic constant and $c>0$ is absolute.
We also prove the cube inequality for every unweighted complete
multipartite graph,
with equality precisely for stars. For three or more parts this
second proof is computer-assisted: finitely many inequalities are
checked in exact rational arithmetic, with full reproduction
instructions given in Section~7. For positive edge weights we give
a return criterion, an exact description of the covariance as a
graph Laplacian, and a reduction at two-vertex cuts. The latter
follows from an inequality for sums of symmetric convex bodies
whose ambient spaces share a line.\footnotemark[2]
\end{abstract}
\footnotetext[1]{\raggedright Public chronology (UTC; \href{https://mathpreprints.org/SKFNT.KSHFQ}{mathpreprints.org/SKFNT.KSHFQ} and \href{https://github.com/david44hello/paper_graphical_zonotopes_returns_multipartite/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-27, 18:25 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25694195}{doi:10.5281/zenodo.25694195} (latest \href{https://doi.org/10.5281/zenodo.25694194}{25694194}) \textperiodcentered{} \href{https://github.com/david44hello/paper_graphical_zonotopes_returns_multipartite/tree/v1}{GitHub v1}
\end{itemize}}
\footnotetext[2]{\raggedright \mathchardef\UrlBigBreakPenalty=10000 \renewcommand{\UrlFont}{\ttfamily\scriptsize}Lean source link (when available): \url{https://github.com/david44hello/paper_graphical_zonotopes_returns_multipartite/tree/main/lean}}
\setcounter{footnote}{2}

\section{Introduction and main results}

\begin{itemize}
\item A local condition on a random walk implies the sharp
cube inequality for the associated graphical zonotope. The
proof allows arbitrarily small nonzero Laplacian eigenvalues.
\item We obtain the inequality in all dimensions for complete
multipartite graphs, including the regular permutohedra, and
for positively weighted graphs reducible to trees by series
and parallel reductions.
\item The covariance is a Laplacian with explicit nonnegative
conductances counting spanning trees and subgraphs with two
independent cycles. One-coordinate laws admit a description by forests.
\end{itemize}

For a convex body $K$ in intrinsic dimension $h\ge1$ denote its
volume by $|K|$, its uniform probability by $U_K$, and write
\[
 L_K=\frac{(\det\Cov U_K)^{1/(2h)}}{|K|^{1/h}},\qquad
 \I(K)=(\sqrt{12}L_K)^{2h}
          =\frac{12^h\det\Cov U_K}{|K|^2}.
\]
These quantities are invariant under invertible affine maps,
and $\I$ multiplies on Cartesian products. The sharp symmetric
slicing conjecture asks whether $\I(K)\le1$ for all
origin-symmetric bodies~\cite[Conjecture~1]{FMS}. A
parallelepiped has $\I=1$.

Graphs are finite, connected and loopless, with $n\ge2$ vertices.
An unweighted graph in our return estimates is always simple.
A one-vertex graph arising by contraction has spanning tree sum
one. Empty products, empty determinants and the volume of a
point in dimension zero are one. Empty traces are zero.
An edge $ij$ of weight $w_{ij}>0$ contributes the segment from
$-w_{ij}(e_i-e_j)$ to $w_{ij}(e_i-e_j)$, using the standard basis
of $\R^n$. Their Minkowski sum $Z$ lies in the zero-sum subspace
of dimension $h=n-1$. Take unit weights unless otherwise stated.
Our convention for the unweighted graphical zonotope differs
from that in~\cite[Definition~2.2]{Post} by translation and a
factor of two. The complete graph gives a regular permutohedron.
The volume is governed by the spanning tree sum
\cite[Proposition~2.4]{Post}. We include the elementary determinant
argument with our volume normalization.

The term simple graph excludes parallel edges.
After combining parallel edges by adding their weights let
$d_i=\sum_j w_{ij}$, with missing weights zero. Set
\[
        P_{ij}=w_{ij}/d_i,\qquad
        \mu=\max_i(P^2)_{ii}=\max_i\sum_j P_{ij}P_{ji}.
\]
Thus $\mu$ is the largest probability of returning to the starting
vertex after two random walk steps.

\begin{theorem}\label{thm:main}
There are absolute constants $\mu_0,c>0$ such that every connected
simple unweighted graph with $\mu\le\mu_0$ satisfies
\begin{equation}\label{eq:main}
                         \log\I(Z)\le-c/\sqrt\mu .
\end{equation}
For positive weights and each fixed $0<\epsilon\le1/2$, the same
conclusion holds with $c=c(\epsilon)>0$ when
$\mu\le\mu_0(\epsilon)$ for some $\mu_0(\epsilon)>0$ and
$\max_{ij}P_{ij}\le1-\epsilon$.
\end{theorem}

For a simple unweighted graph of minimum degree $\delta$ we have
$\mu\le1/\delta$. Theorem~\ref{thm:main} therefore gives a
strict bound for all sufficiently large $\delta$. The rate in
\eqref{eq:main} concerns the normalized determinant, before taking
the dimension root. Theorem~\ref{thm:parts} treats all complete
multipartite graphs by a separate argument, with strictness
unless the graph is a star. Corollary~\ref{cor:cut} reduces the
weighted problem to three-vertex-connected graphs and includes
these series and parallel reductions.

\paragraph{Relation to prior work.}
Earlier work establishes the sharp cube bound for zonotopes with at most six generators beyond the dimension~\cite{GoelSixExtra} and compares the radius distribution of isotropic zonotopes with that of the cube, using sparse random lifts for a sharpness construction~\cite{GoelRadius}. The present paper works on fixed graphs with arbitrarily many edges beyond a tree, without relying on generator-stationarity reductions or bounded-excess computations: we establish an exact graph-Laplacian representation of the covariance, a random-walk return criterion with no spectral gap condition, a general common-line addition inequality yielding two-vertex cut reductions, and the complete multipartite inequality.

\paragraph{Outline.}
We use the marginal law in Proposition~\ref{prop:marginal} to
control the loss in a diagonal bound for the determinant.
The return traces in Proposition~\ref{prop:walk} enter through
a single prescribed path in a random spanning tree. They also
control the logarithm of a principal minor of the normalized
Laplacian. In Theorem~\ref{thm:anchor} we remove a few coordinates
to handle the small eigenvalues, then restore the dimension by
taking sums over cuts selected using harmonic functions. The
argument up to and including the two-vertex reduction is analytic.
Only the final complete multipartite argument with three or more
parts uses finite arithmetic by computer. The general weighted and
unweighted graph questions and the full symmetric slicing conjecture
remain open.

\section{Trees, tiles and harmonic measure}\label{sec:trees}

Let $G$ be connected on $n\ge2$ vertices without loops. Each edge
$e$ has a positive weight $w_e$. Parallel edges may be listed
separately. Choose either orientation for each edge and write
$b_e=e_i-e_j$ for its incidence vector. The graphical zonotope is
\[
   Z=Z(G)=\sum_{e}[-w_e b_e,w_e b_e]\subset E=\mathbf1^\perp.
\]
Write $X$ for a uniform point of $Z$ and $C=3\Cov X$. Volumes and
determinants are in $E$ unless otherwise indicated. Let $D$ be the
diagonal matrix of weighted degrees $d_i$, $A$ the weighted adjacency
matrix and $L=D-A$ the Laplacian. For the random walk $P=D^{-1}A$
set
\[
  Q=D^{1/2} P D^{-1/2},\qquad H=I-Q,\qquad
  R_j=\tr Q^j,\quad r_i=(P^2)_{ii},\quad \mu=\max_i r_i .
\]
Use $L^+$ and $H^+$ for the inverses on the respective orthogonal
complements of the nullspaces, extended by zero on the nullspaces.
For edge sets $F$ put $w(F)=\prod_{e\in F}w_e$. Let
$\tau=\sum_T w(T)$, summing over spanning trees, and choose a
random spanning tree $\mathcal T$ with probabilities $w(T)/\tau$.
We include the elementary determinant arguments to fix normalizations.

\begin{lemma}\label{lem:tree}
Every principal cofactor of $L$ is $\tau$. For the matrix $M$ of
columns $\sqrt{w_e}D^{-1/2}b_e$ the matrix $M^\top H^+M$ is an
orthogonal projection and
\[
   \Pr(F\subseteq\mathcal T)=\det(M_F^\top H^+ M_F)
\]
where $M_F$ retains the columns indexed by $F$.
In particular the inclusion probability of $e$ is
$w_e b_e^\top L^+ b_e$.
\end{lemma}
\begin{proof}
Delete any one row of the incidence matrix. Its maximal minors
are zero away from spanning trees by rank and have magnitude one
on trees by leaf elimination. Cauchy--Binet proves the cofactor
formula. Since $MM^\top=H$, the projection assertion follows.
On $(\sqrt{d_i})^\perp$, the squared maximal minors of $M$ are
proportional to tree weights, because the transformation of $E$
onto this subspace is fixed and invertible. Multiply each column
outer product in the sum $MM^\top$ by $1+t_e$ and divide the new
determinant on the subspace by the original. By Cauchy--Binet
the ratio is $\E\prod_{e\in\mathcal T}(1+t_e)$. By the determinant
lemma it equals $\det(I+\operatorname{diag}(t_e)M^\top H^+M)$.
Compare coefficients. The same proof using columns $\sqrt{w_e}b_e$
gives the formula with $L^+$.
\end{proof}

\paragraph{The uniform point.}
Write $x=\sum_e w_e b_e u_e$ with $|u_e|\le1$ and maximize
$\sum_e w_e h_e u_e$ on each fiber for fixed generic $h_e$.
For a spanning tree $T$ interpolate by a vertex potential $p$
with $b_e^\top p=h_e$ on $T$. Fix
$u_e=\operatorname{sign}(h_e-b_e^\top p)$ off $T$, with no ties
by genericity. All free choices of the remaining $u_e$ are
maximizers on their fibers, as seen by subtracting $p^\top x$
from the objective. Each maximizer so obtained is unique on its
fiber by independence of the tree columns.

Conversely almost every $x$ avoids all images of cube faces of
dimension below $n-1$ and all images with nonspanning free columns.
A maximizing vertex on the fiber must then have exactly $n-1$ free
coordinates forming a tree, since a dependence would allow a line
through the vertex. Perturbing one active bound inward while adjusting
the free coordinates forces its stated sign. This proves a tiling.
The Euclidean volume of each tile is $2^{n-1}\sqrt n\,w(T)$ by
the incidence minors, reinstating the deleted row. Hence we may
sample $X$ by choosing $\mathcal T$ and then taking independent
uniform coordinates on $[-1,1]$ on its edges with the other signs
fixed as above. We obtain
\begin{equation}\label{eq:normalization}
 |Z|=2^{n-1}\sqrt n\,\tau,\qquad
 \I(Z)=\frac{\det_E C}{n\tau^2}
      =\frac{\det C_{\widehat i,\widehat i}}{\tau^2}
\end{equation}
for every deleted coordinate $i$, since $C$ has null vector
$\mathbf1$ and rank $n-1$.

\begin{lemma}\label{lem:root}
Given a tree on a nonempty vertex set $S$ with edge set $F$, its
probability of inclusion is $w(F)\det L_{RR}/\tau$, where $R=S^c$.
Conditionally on its inclusion, deleting $F$ gives a forest with
one root from $S$ in each component, sampled proportionally to the
product of edge weights. For $i\in S$ the probability $h(v)$ that
$v$ belongs to the component rooted at $i$ is harmonic on $R$
with boundary values one at $i$ and zero on $S\setminus\{i\}$.
This function minimizes the energy $h^\top Lh$ for its boundary
values, and the minimum is $d_i(1-\sum_j P_{ij}h(j))$.
\end{lemma}
\begin{proof}
Contract $S$ to a single root. Its cofactor counts the weighted
extensions by Lemma~\ref{lem:tree}. Orient the corresponding
forests toward the roots. For $v\in R$, mark a neighbor $u$ with
an incident edge from $v$ and weight the forest by the extra
factor of that edge's weight. If $v$ leads to $i$ and $u$ does not,
replace the outgoing edge of $v$ by the marked edge and mark the
old outgoing edge. This is a weight-preserving bijection to the
opposite case. Summing gives $\sum_u w_{vu}(h(v)-h(u))=0$,
using total weights. The energy assertions follow by expanding
around $h$ and using the harmonic equation.
\end{proof}

\section{The covariance graph and the marginal at a vertex}\label{sec:theta}

We use positive weights and allow parallel edges. Write $X$ for a
uniform point of the graphical zonotope $Z$, $C=3\Cov X$, and $\tau$
for the weighted spanning tree sum. For an edge set $S$ put
$w(S)=\prod_{e\in S} w_e$. Let $T$ be a random spanning tree
with probabilities $w(T)/\tau$ and put $\delta_e=\Pr(e\notin T)$.

A theta consists of three edge-disjoint and internally vertex-disjoint
paths with the same two distinct endpoints. A path may be a single
edge. For distinct vertices $i,j$ let $\Theta_{ij}$ be the sum of
$w(S)$ over connected spanning subgraphs $S$ consisting of a theta
with endpoints $i,j$ and trees attached to it at single vertices.
Each edge set is counted once.

\begin{theorem}\label{thm:theta}
The matrix $C$ is a graph Laplacian. Its conductance between $i,j$ is
\begin{equation}\label{eq:theta}
          c_{ij}=-C_{ij}=\sum_{e\text{ joining }i,j}
                    w_e^2(1+2\delta_e)+\frac{6\Theta_{ij}}{\tau}.
\end{equation}
In particular all distinct coordinates have nonpositive covariance,
and $\I(Z)=\tau(c)/\tau^2$, where $\tau(c)$ is the spanning tree
sum with conductances $c_{ij}$.
\end{theorem}

\begin{proof}
Use the tiling with basis $T$. For each oriented edge $e=ij$ write
$b_e=e_i-e_j$ and take objective coefficient $w_e h_e$, with the
$h_e$ generic. Interpolation on the tree assigns vertex potentials
satisfying $p_i-p_j=h_e$ on tree edges. Each omitted edge has fixed
sign $\sigma_e=\operatorname{sign}(h_e-p_i+p_j)$. The free coordinates
are independent uniforms on $[-1,1]$. The terms in $3\E XX^\top$
from a single edge therefore contribute
$w_e^2(1+2\delta_e)b_e b_e^\top$.

Group the cross terms from distinct omitted edges $e,f$ by
$S=T\cup\{e,f\}$. For each unordered pair the contribution is
\[
       \frac{3w(S)}{\tau}\sigma_e\sigma_f
                 (b_e b_f^\top+b_f b_e^\top).
\]
The paths in $T$ joining the endpoints of the two omitted edges
intersect in at most one path. If they have no edge in common, the
two resulting cycles are edge-disjoint and meet in at most one
vertex. Otherwise their union with $e,f$ is a theta. In each case
the remaining edges of $S$ are bridges. We may orient the edges
as convenient for each $S$, reversing $h_e$ with its edge.

For two edge-disjoint cycles orient each consistently. A spanning
tree in $S$ omits one edge of each cycle. On each omitted edge the
sign is that of the sum of the $h_e$ around its cycle, independent
of the location of the omission. Thus the sum vanishes since the
incidence vectors telescope around each cycle.

For a theta orient the three paths from $i$ to $j$ and let
$H_1,H_2,H_3$ be the sums of the $h_e$ on them. Each spanning
tree in $S$ keeps one path intact and omits one edge of each of
the others. If path $l$ is intact then $p_i-p_j=H_l$. The sign on
the omitted edge of path $r$ is $\operatorname{sign}(H_r-H_l)$.
The three sums are distinct by genericity. Summing the incidence
vectors over the possible omissions on a broken path gives $e_i-e_j$.
The products of the two signs for the three choices of intact path
are positive, negative and positive in increasing order of $H_l$.
Thus the total contribution from $S$ is
\[
                   \frac{6w(S)}\tau(e_i-e_j)(e_i-e_j)^\top .
\]
This proves \eqref{eq:theta}. The determinant assertion follows
from the Laplacian cofactor formula applied to $C$.
\end{proof}

\begin{proposition}\label{prop:marginal}
Fix a vertex $i$. Sample $T$ and let $\mathcal F$ be the components
of $T-i$. For $A\in\mathcal F$, let $w(i,A)$ be the sum of weights
of all edges of the original graph from $i$ to $A$.
For this fixed vertex, the marginal law of $X_i$ is obtained by taking, given $\mathcal F$, a sum
of independent centered uniforms with half-lengths $w(i,A)$.
In particular for $d_i$ the weighted degree,
\begin{equation}\label{eq:vertex}
  C_{ii}=\E_T\sum_{A\in\mathcal F} w(i,A)^2,\qquad
  b_i=1-\frac{C_{ii}}{d_i^2}
     =\Pr\{i\text{ lies on the path from }j\text{ to }k\text{ in }T\},
\end{equation}
where $j,k$ are sampled independently of each other and of $T$
from the walk transition probabilities at $i$.
\end{proposition}

\begin{proof}
Orient the incident edges out of $i$ and choose distinct $h_e$ on
them. Take all remaining $h_e$ generically small enough that the
absolute value of any tree path sum avoiding $i$ is smaller than
every positive gap between the chosen values. This choice is possible
by finiteness. Given the forest $T-i$, each component independently
chooses one edge to $i$ with probability proportional to its weight.
The sign of each other edge from $i$ to this component is determined
by comparing its $h_e$ to that of the chosen edge, since the remaining
path sum cannot reverse the comparison. As the choice ranges over
the edges in order of $h_e$, the intervals for this component's
contribution tile $[-w(i,A),w(i,A)]$. Indeed each interval has
half-length the chosen weight and center the sum of the weights above
it minus the sum below it. The probabilities are proportional to
the lengths. This proves the law and the second moment formula.
The two sampled neighbors have a path through $i$ precisely when
they are in different components, which gives the last identity.
\end{proof}

\section{Counting returns by a single tree path}\label{sec:walk}

Combine parallel edges by adding their weights. Write $w_{ij}$ for the
weight of an edge, zero when absent, and put $P_{ij}=w_{ij}/d_i$.
By \eqref{eq:vertex},
\[
 b_i=1-C_{ii}/d_i^2
 =\Pr\{\text{the tree path between }j\text{ and }k\text{ contains }i\},
\]
where $j,k$ are independent samples from row $i$ of $P$, independent
of the weighted spanning tree $T$. Write $B=\sum_i b_i$.
We will compare this sum with return probabilities of the walk on
the original graph. We count a simple closed walk by prescribing the
tree path from $i$ to $j$, leaving $k$ free. For the two-step returns
we also exploit the symmetry in $j,k$. Recall from Section~\ref{sec:trees}
that $Q=D^{1/2}PD^{-1/2}$, $R_a=\tr Q^a$, and $r_i=(P^2)_{ii}$; for a
vertex set $W$, we write $Q_{WW}^{\,\ell}$ for the $\ell$-th power of the
principal submatrix of $Q$ indexed by $W$ (retaining the original degrees
in $D$).

\begin{proposition}\label{prop:walk}
Fix $0<\epsilon\le 1/2$. Suppose $\max_{ij}P_{ij}\le1-\epsilon$.
Let $\kappa=\epsilon^2/1000$ and let $m$ be the largest even integer
at most $\kappa/\sqrt\mu$. For sufficiently small $\mu$ depending
only on $\epsilon$, with $U=\sum_{a=2}^m R_a$, one has
\begin{equation}\label{eq:walkglobal}
 B\ \ge\ 2\sum_{a=2}^m R_a/a+(\epsilon^2/10)U .
\end{equation}
Independently of the transition bound, for every vertex set $W$
with $r_i\le u$ on $W$, for all sufficiently small $u>0$, and for
$\ell$ the largest even integer at most $.01/\sqrt u$,
\begin{equation}\label{eq:walklocal}
              B\ \ge\ (\ell/4)\tr(Q_{WW}^{\,\ell}).
\end{equation}
\end{proposition}

\subsection{Two direct events}

Fix $i$ and a set $J$ of neighbors with $z_j=P_{ij}\le\theta$ on
$J$. Call a sample $j$ direct in $J$ if $j\in J$ and $ij\in T$.
Suppose $r_i\le u$ and $\theta=u^{1/4}$. We claim that the
contribution to $b_i$ when at least one sample is direct in $J$ is
at least
\begin{equation}\label{eq:directpair}
              (2-o(1))\sum_{j\in J} z_j P_{ji}
\end{equation}
uniformly as $u\to0$.

Let $t_j=\Pr(ij\in T)$ and $\delta_j=t_j-z_j$. The contribution
when the first sample is direct in $J$ is exactly
$F=\sum_{j\in J}z_j\delta_j$. Indeed, conditional on $ij\in T$,
the probability for the second sample to be in the branch of $j$
at $i$ is the effective conductance between $i,j$ divided by $d_i$,
by Lemma~\ref{lem:root} with these two roots. The conductance is
$w_{ij}/t_j$ by Lemma~\ref{lem:tree}.
Indeed minimizing $h^\top Lh$ for $h_i-h_j=1$ gives
$1/((e_i-e_j)^\top L^+(e_i-e_j))$ by Cauchy--Schwarz, with
equality at a multiple of $L^+(e_i-e_j)$. The probability of the
complementary event is $1-z_j/t_j$, giving the term
$z_jt_j(1-z_j/t_j)=z_j\delta_j$ above. Also
\[
                   \delta_j\ge (1-z_j)^2 P_{ji}.
\]
To see this, bound the resistance below by
$2(x_i-x_j)-x^\top Lx$ at the vector supported on $i,j$ with
$x_i=1/d_i$, $x_j=-(1-z_j)/d_j$, and multiply by $w_{ij}$.

For the overlap, orient the star out of $i$. Its principal block
in the edge inclusion projection of Lemma~\ref{lem:tree} is
$vv^\top+M$ with $v_j=\sqrt{z_j}$ and $M\succeq0$. Indeed $v$,
extended by zero, is a normalized row of the weighted incidence
matrix. Hence $M_{jj}=\delta_j$. For $j\ne k$ the inclusion
probability of both edges is the corresponding two by two minor,
at most
\[
 z_j\delta_k+z_k\delta_j-2\sqrt{z_jz_k}M_{jk}+\delta_j\delta_k .
\]
The right hand side is also nonnegative when $j=k$, when the path
event is impossible. Multiply by $z_jz_k$ and sum over $J^2$.
The term with minus sign has nonpositive sum by positivity of $M$.
Thus the overlap is at most $2\theta F+F^2$. If $F\le\sqrt u$,
inclusion-exclusion proves \eqref{eq:directpair}. Otherwise $F$
alone suffices since $\sum_{j\in J}z_jP_{ji}\le u$.

\subsection{A path with some neighbors excluded}

Let $W$ satisfy the condition of \eqref{eq:walklocal}. Take a
rooted closed walk of length $a\ge2$ in $W$ whose first $a$ vertices
are distinct, and denote their set by $S$. The case $a=2$ is an
edge used twice. Call the root $i$ and the penultimate vertex $j$.
Let $\mathcal P$ be the path from $i$ to $j$ before the closing step.
For any vertex set $J$ write $P_i(J)=\sum_{k\in J}P_{ik}$.
The contribution to $b_i$ from choosing $j$ as the first sample,
having $\mathcal P\subset T$ and having the second sample outside
$J$ is at least the walk probability multiplied by
\begin{equation}\label{eq:onepath}
           e^{-\sqrt{au}}\big(1-P_i(S\cup J)\big)^2.
\end{equation}
These events can be summed over the walks, since $j$ and its
unique tree path from $i$ specify the walk.

For the proof set $s=\sum_{v\in S}d_v$ and let $N$ be the matrix of
incidence columns of the path, multiplied on the left by $D^{-1/2}$.
Then
\[
 \Pr(\mathcal P\subset T)
 =\left(\prod_{e\in\mathcal P}w_e\right)\det(N^\top H^+N)
 \ \ge\ \left(\prod_{e\in\mathcal P}w_e\right)
            \frac{s}{\prod_{v\in S}d_v}\,e^{-\sqrt{au}} .
\]
The equality is Lemma~\ref{lem:tree}
using the degree-normalized incidence matrix, which has the same row
space as before normalization. By the path incidence minors
$\det(N^\top N)=s/\prod_{v\in S}d_v$. The range of $N$ is the
space on $S$ orthogonal to the unit vector $v$ with coordinates
$\sqrt{d_k/s}$ there. For an orthonormal basis matrix $V$ of that
range, the Schur complement on the complement of the kernel gives
$V^\top H^+V\succeq(V^\top HV)^{-1}$. Thus
\[
 \log\det(V^\top H^+V)\ge \tr(V^\top QV)
       =-v^\top Q_{SS}v\ge-\|Q_{SS}\|_{\rm F}\ge-\sqrt{au},
\]
where the subscript denotes the Frobenius norm and each squared
row norm is at most $u$.

Condition on the path, so the remaining forest has roots $S$.
The second sample must belong to the component rooted at $i$.
Put $O=S^c$ and $g=(w_{ik})_{k\in O}$, and obtain $g'$ by setting
its entries in $J$ to zero. By Lemma~\ref{lem:root} the conditional
probability of success outside $J$ is
\[
 \frac{(g')^\top L_{OO}^{-1}g}{d_i}
 \ \ge\ \frac{(g')^\top L_{OO}^{-1}g'}{d_i}
 \ \ge\ \frac{d_i}{s}\big(1-P_i(S\cup J)\big)^2 .
\]
Indeed the inverse is entrywise nonnegative by the maximum principle.
For the second inequality test the quadratic variational formula
with the constant $\sum_k g'_k/s$ on $O$, using that the total
edge weight leaving $S$ is at most $s$. For empty $O$ use the
trivial zero bound. Multiplication by the path bound and the
first-sample probability $w_{ij}/d_i$ proves \eqref{eq:onepath}.

\subsection{Averaging the losses}

Continue with $W$ and $u$. Write $M=Q_{WW}$ and
$T_a=\tr(M^a)$. Let $0<\eta\le .01$ be fixed, $h$ the largest even
integer at most $\eta/\sqrt u$, and $U_W=\sum_{a=2}^h T_a$.
Classify edges within $W$ as light when both transition
probabilities are at most $\theta=u^{1/4}$, and heavy otherwise.
Only one direction of a heavy edge can exceed $\theta$ since
$P_{ij}P_{ji}\le u$. Split $T_2=L_2+H_2$ into contributions of
light and heavy edges, counting both orientations.

For $i\in W$ let $J_i=\{j\in W:P_{ji}>\theta\}$. Thus
$P_i(J_i)\le u/\theta$. Reserve the events of \eqref{eq:directpair}
with $J=J_i$, whose total contribution is at least $(1-o(1))H_2$.
For the remaining count apply \eqref{eq:onepath} with $J=J_i$ and
$j\notin J_i$. Neither sample is then in $J_i$. At length two this
retains all light edges with factor $1-o(1)$, and one orientation
of each heavy edge. If all transitions within $W$ are at most
$1-\epsilon$, the factor on that orientation is at least
$\epsilon^2-o(1)$. We may also take $\epsilon=0$ without any
transition restriction.

For lengths $3\le a\le h$ the probability of a rooted walk is the
product of the entries of $M$ along it, since the degree factors
telescope. We bound three losses from the traces.
\begin{enumerate}
\item A repeated vertex among the first $a$ positions at distance
$b$ costs, by cyclic rotation for any such pair of positions,
\[
              \sum_{i\in W}(M^b)_{ii}(M^{a-b})_{ii}\le u T_{a-b}
              \qquad (2\le b\le a-2).
\]
Adjacent coincidences have zero mass. Here $\|M\|\le1$, so for
$b\ge2$ we have $|(M^b)_{ij}|\le\sqrt{r_i r_j}$ by Cauchy.
Summing over pairs and lengths costs at most $u h^2 U_W$.
\item For $j\in J_i$ the closing step is heavy. Let $F$ keep just
the entries of $M$ with $P_{ji}>\theta$. Its norm is at most
$\sqrt{u/\theta}$. Indeed $F_{ij}=\sqrt{P_{ij}P_{ji}}$ there.
Cauchy on the bilinear form uses row sums at most $u/\theta$
for the first factor before taking square roots and column sums
at most one for the second. Hence the discarded mass at length $a$
is at most
\[
     \left|\tr(FM^{a-1})\right|
        \le\sqrt{u/\theta}\sum_{\lambda\in{\rm spec}(M)}|\lambda|^{a-1}
\]
with eigenvalues counted with multiplicity. Round $a-1$ down to
the nearest even integer. Each even trace occurs at most twice, so
the total is $o(U_W)$.
\item The exponential and the $P_i(J_i)$ term in \eqref{eq:onepath}
cost $o(U_W)$ uniformly. The remaining loss is at most twice the
sum of walk probabilities weighted by $P_i(S)$. For a position at
distance $b$ from the start, allowing repetitions for an upper bound,
the sum before the factor two is
\[
           \sum_{i,j\in W}P_{ij}(M^b)_{ij}(M^{a-b})_{ji}.
\]
If $2\le b\le a-2$, this is at most $uT_2$ by the same Cauchy
bound with $r_i$ replaced by $(M^2)_{ii}$ on both factors.
For $b=1$ or $a-1$ it is at most $\sqrt u\, T_2$ since
$\sum_{j\in W}P_{ij} M_{ij}\le\sqrt{(M^2)_{ii}}$ and the other
power is bounded entrywise by $\sqrt{u(M^2)_{ii}}$.
Thus this loss including the factor two is at most
$(4h\sqrt u+2h^2u)T_2$.
\end{enumerate}
Combining gives
\begin{equation}\label{eq:walkfirst}
 B\ge U_W+\tfrac12\epsilon^2 H_2-(4\eta+3\eta^2+o(1))U_W .
\end{equation}
The $o(1)$ terms tend to zero uniformly in $W$ as $u\to0$.
If $U_W=0$, all the counted masses and error terms vanish.

\begin{proof}[Proof of Proposition~\ref{prop:walk}]
With $\eta=.01$ and $\epsilon=0$, \eqref{eq:walkfirst} and the even
powers give $B\ge U_W/2\ge hT_h/4$, proving \eqref{eq:walklocal}.
For the full vertex set put $u=\mu$ and $\eta=\kappa$. Independently
apply \eqref{eq:directpair} to the set of all neighbors $j$ with
$P_{ij}\le\theta$. This gives
\[
                   B\ge 2L_2+H_2-o(U).
\]
Take this with weight $1/4$ and \eqref{eq:walkfirst} with weight
$3/4$. Before errors the margin over $2\sum_{a=2}^m R_a/a$ is
at least
\[
           L_2/4+3\epsilon^2 H_2/8+\tfrac1{12}\sum_{a=3}^m R_a .
\]
This is at least $\epsilon^2 U/4$ since $\epsilon\le1/2$.
The errors are bounded by $(5\kappa+o(1))U$, which proves
\eqref{eq:walkglobal}.
\end{proof}

For simple unweighted graphs remove the leaves first. Each nonleaf loses
at most a fraction $\mu$ of its degree since a step to a leaf gives
a certain return. For $\mu<1/2$ the remaining graph is connected,
nonempty and of minimum degree at least two. The new maximum
two-step return is at most $\mu/(1-\mu)^2$, by the two degree
denominators in each term. Thus $\epsilon=1/2$ applies on the
remaining graph. Reattaching a leaf adds an interval factor up to a
linear map and leaves $\I$ unchanged.

\section{From return estimates to the determinant}\label{sec:anchor}

We give a criterion for a sequence of connected graphs with positive
edge weights. All constants in this section are independent of the
graphs. Write $H=I-Q$ for the normalized Laplacian,
$r_i=(P^2)_{ii}$, $\mu=\max_i r_i$, $R_a=\tr P^a$, and
$B=\sum_i b_i$ with $b_i$ from \eqref{eq:vertex}.
Subscripts on matrices specify row and column restrictions.
In particular $Q_{WW}^{\,l}$ means that we restrict to $W$
\emph{before} taking the power, retaining the original degrees.

\begin{theorem}\label{thm:anchor}
Suppose $\mu\to0$. Assume there are even integers $m\to\infty$
and a fixed $\eta>0$ such that, with $U=\sum_{a=2}^m R_a$,
\begin{equation}\label{eq:anchorglobal}
                  B\ge 2\sum_{a=2}^m R_a/a+\eta U .
\end{equation}
Assume also that for some fixed $0<b<2$ and positive constants
$c_1,c_2,c_3,u_0$ the following holds. For every $0<u\le u_0$
and every vertex set $W$ with $r_i\le u$ on $W$, there is an even
integer $l$ such that
\begin{equation}\label{eq:anchorlocal}
    c_1u^{-b}\le l\le c_2u^{-b},\qquad
                    B\ge c_3 l\,\tr Q_{WW}^{\,l}.
\end{equation}
Then eventually $\log\I(Z)\le-cB\le-c' m$ for positive constants
$c,c'$.
\end{theorem}

A power series for the log determinant has a potentially large
remainder near the eigenvalue one of $Q$. We select a small set
of vertices, called anchors, and first control the determinant
with their rows and columns removed. To recover the missing
coordinates we use sums of $X_i$ over cuts of the original graph.
The cost of these cuts will be bounded by the remainder for
the smaller matrix.

\subsection*{Selecting the anchors}

Write $0=\sigma_1<\sigma_2\le\cdots\le\sigma_n$ for the eigenvalues
of $H$. Let $p$ count those below $1/m$, and let $V$ have the
corresponding orthonormal eigenvectors as columns. By the even
powers and nonnegativity of all return traces,
\begin{equation}\label{eq:anchorcount}
       U\ge (m/2)R_m\ge m/2,\qquad
       p\le4R_m\le 8U/m .
\end{equation}
Indeed $(1-1/m)^m\ge1/4$. We have $p<n$ since $\tr H=n$.

\begin{lemma}\label{lem:anchorselection}
There is a nonempty set $S$ of at most $p$ vertices whose
complement $R$ satisfies
\begin{equation}\label{eq:anchorminor}
       -\log\det H_{RR}\le -\sum_{j>p}\log\sigma_j+o(B).
\end{equation}
\end{lemma}

\begin{proof}
Put $K=V^\top(H+\operatorname{diag}(r_i^2))V$. All $r_i$ are
positive. We first show
\begin{equation}\label{eq:anchorperturb}
                         -\log\det K=o(B).
\end{equation}
For small $t>0$ let $N(t)$ count the eigenvalues of $K$ at most
$t$. On the corresponding subspace lifted by $V$, each unit
vector $x$ satisfies
\[
               x^\top H x\le t,\qquad \sum_i r_i^2 x_i^2\le t .
\]
Let $W=\{i:r_i\le t^{1/4}\}$. The squared norm outside $W$ is
at most $t^{1/2}$, so restriction to $W$ is injective on this
subspace. The $H$-energy of $x$ truncated to $W$ is at most
$2t+4t^{1/2}$ by $\|H\|_{\rm op}\le2$. By the min--max principle,
$Q_{WW}$ has at least $N(t)$ eigenvalues at least $1-O(\sqrt t)$.
Apply \eqref{eq:anchorlocal} with $u=t^{1/4}$. Since $l\sqrt t$
tends to zero with $t$, each of these eigenvalues contributes
at least $1/2$ to the even trace for sufficiently small $t$. Thus
$N(t)=O(Bt^{b/4})$. All eigenvalues of $K$ are at most
$1/m+\mu^2<1$ eventually. Integrating $N(t)/t$ from zero to
$1/m$ costs $O(Bm^{-b/4})$, and from $1/m$ to one at most
$p\log m=o(B)$ by \eqref{eq:anchorglobal} and \eqref{eq:anchorcount}.
This gives \eqref{eq:anchorperturb}.

In the eigenbasis,
$K=\operatorname{diag}(\sigma_1,\ldots,\sigma_p)
      +V^\top\operatorname{diag}(r_i^2)V$.
Expand the determinant by multilinearity and Cauchy--Binet to obtain
\[
 \det K=\sum_{|S|\le p}\left(\prod_{i\in S} r_i^2\right)
     \sum_{\substack{J\subseteq\{1,\ldots,p\}\\ |J|=|S|}}
       \det(V_{S,J})^2\prod_{j\in\{1,\ldots,p\}\setminus J}\sigma_j .
\]
The empty $S$ contributes zero. Complete $V$ to an orthogonal
eigenbasis of $H$. In the Cauchy--Binet expansion of $\det H_{RR}$
retain the eigenvector sets containing all columns beyond $p$.
Complementary minors give the inner sum above times
$\prod_{j>p}\sigma_j$ as their contribution. The remaining terms
are nonnegative. The outer weights sum to at most
$\exp(\sum_i r_i^2)\le\exp(\mu R_2)=\exp(o(B))$ by
\eqref{eq:anchorglobal}. Taking the largest of the inner sums
now gives \eqref{eq:anchorminor}.
\end{proof}

\subsection*{The small Dirichlet eigenvalues}

Take $S$ from Lemma~\ref{lem:anchorselection} and write $s=|S|$.
The matrix $H_{RR}$ is positive definite by connectivity. Write
$0<\gamma_1\le\cdots\le\gamma_{n-s}$ for its eigenvalues, setting
$\gamma_j=2$ for larger indices if needed. We claim
\begin{equation}\label{eq:anchorDirichlet}
 -\log\det H_{RR}\le \sum_{a=2}^m R_a/a+o(B),\qquad
             \sum_{j=1}^p\log^+(1/\gamma_j)=o(B),
\end{equation}
where $\log^+v=\max(0,\log v)$.

For $-1\le x<1$ put
$E_m(x)=-\log(1-x)-\sum_{a=1}^m x^a/a$.
On $[-1,0]$ the alternating series places it in $[-|x|^m/m,0]$.
On $[0,1)$ it is between zero and $x^m\log(1/(1-x))$ by the
series. Thus the positive remainders at $1-\sigma_j$ for $j>p$
sum to at most $R_m\log m=o(B)$. Dropping the first $p$ eigenvalues
of $Q$ in the power sums only decreases them since the omitted
eigenvalues are positive. Since $R_1=0$, \eqref{eq:anchorminor}
gives the first inequality of \eqref{eq:anchorDirichlet}.

For the reverse comparison of power sums, the walks lost by
deleting $S$ give
\[
   0\le R_a-\tr Q_{RR}^a\le as\mu \qquad (2\le a\le m).
\]
Indeed, mark a visit to $S$, cyclically shift to start at that
visit, and use $(P^a)_{ii}=(Q^a)_{ii}\le r_i$ by
$\|Q\|_{\rm op}\le1$. Hence the truncated series for $Q_{RR}$
falls short of the original by at most $ms\mu=o(B)$.
The negative remainders for $Q_{RR}$ have total absolute value at
most $R_m/m$. The first bound of \eqref{eq:anchorDirichlet}
therefore forces the positive remainders to sum to $o(B)$.
Each $\log^+(1/\gamma_j)$ is at most the positive part of its
remainder plus $1+\log m$. Since $p(1+\log m)=o(B)$, this proves
the claim.

\subsection*{Extending cuts of the anchor set}

Form the Schur complement
\[
                  L_* = L_{SS}-L_{SR} L_{RR}^{-1} L_{RS}.
\]
This is the Laplacian of a connected weighted graph on $S$.
Indeed $L_{RR}$ is positive definite, and its inverse has nonnegative
entries by the maximum principle. Thus $L_*$ has nonpositive
off-diagonal entries. It has row sums zero, and its quadratic
form gives the minimum energy of extensions of the prescribed
values on $S$, by completing the square. Its kernel consists
exactly of the constants. Write $\tau_*$ for its spanning tree
sum, with $\tau_*=1$ if $s=1$. The capacity of a cut is the sum
of the weights of its crossing edges.

\begin{lemma}\label{lem:anchorcuts}
There are $s-1$ cuts of the original graph whose indicators
restricted to $S$ form an integer basis modulo constants and whose
capacities $c_1,\ldots,c_{s-1}$ satisfy
\begin{equation}\label{eq:anchorcost}
       \log\frac{\prod_j c_j}{\tau_*}
           \le C_0 s+C_0\sum_{j=1}^s\log^+(1/\gamma_j)
\end{equation}
for an absolute constant $C_0$.
\end{lemma}

\begin{proof}
The case $s=1$ is immediate. Start with singleton groups of
anchors. At a stage with $q\ge2$ groups, identify the vertices of
each group in the graph with Laplacian $L_*$. Discard loops and
sum parallel weights. Denote the degrees in this contracted graph
by $a_i$, indexing groups by $i$. On the original graph let $h_i$
be the harmonic extension from $S$ of the indicator of group $i$.
These functions are nonnegative and sum to one. Their energies are
$a_i$ by the minimizing property of the Schur complement.

\paragraph{Extending a group indicator.}
Put $\gamma=\gamma_{\lceil q/32\rceil}$. We claim that at least
half the groups admit an extension of their indicator to a cut
of the original graph of capacity at most
\begin{equation}\label{eq:anchorthreshold}
                         C_1 a_i/\sqrt\gamma
\end{equation}
for an absolute $C_1$. Define
\[
 g_i=\big(\min\{h_i-1/8,7/8-h_i,1/8\}\big)_+,\qquad
 t_i=\sum_{v\in R}d_v g_i(v)^2 .
\]
These functions vanish on $S$, have energy at most $a_i$ by
the Lipschitz bound of one, and at each vertex at most eight
are nonzero.

Suppose $k\ge q/2$ groups have $t_i>64a_i/\gamma$.
For these groups normalize $g_i$ by dividing by $\sqrt{t_i}$.
Their Gram matrix for the degree-weighted inner product has trace
$k$ and operator norm at most eight by pointwise overlap and
Cauchy--Schwarz. Thus at least $k/16$ eigenvalues are at least
$1/2$, as seen by summing the eigenvalues. On each edge at most
sixteen normalized functions have nonzero difference. A combination
with coefficient vector $z$ therefore has energy at most
$16(\gamma/64)|z|^2$. On the indicated eigenspace its squared
degree-weighted norm is at least $|z|^2/2$. This produces a subspace
of dimension at least $\lceil q/32\rceil$ of functions vanishing
on $S$ with Rayleigh quotient at most $\gamma/2$. This is impossible
by the min--max principle, since the normalized matrix for this
problem is $H_{RR}$. If $\lceil q/32\rceil>|R|$, the dimension
alone gives the contradiction.

For any remaining group, threshold $h_i$ uniformly in $[1/4,3/4]$.
Edges with an endpoint where $h_i\in[1/4,3/4]$ have total weight
at most $64t_i$, since $g_i=1/8$ there. Their expected contribution
to the cut is at most $2\sqrt{64t_i a_i}$ by Cauchy--Schwarz,
using that the crossing probability is at most twice the absolute
difference on the edge. Any other edge that can be cut has difference
at least $1/2$, so these edges contribute at most $4a_i$.
This proves \eqref{eq:anchorthreshold} by averaging, since
$\gamma\le2$.

\paragraph{Choosing the next contraction.}
A weighted random spanning tree of the contracted graph has expected
degree less than four at more than half its vertices, since the
expected total is $2(q-1)$. Choose a group $i$ with this property
and \eqref{eq:anchorthreshold}. Some neighbor $j$ satisfies
\[
               a_i\,\tau_{\rm after}/\tau_{\rm before}<4,
\]
where the two tree sums refer to merging $i,j$ and to the current
graph, respectively. Indeed, the probability of including their edge
is its weight times this ratio by contraction. Sum over the neighbors
and use that their weights sum to $a_i$.

Store a cut from \eqref{eq:anchorthreshold} for group $i$, merge
$i,j$ and continue. The recorded indicators on $S$ form the claimed
integer basis modulo constants. At each step any integer function
constant on the current groups becomes constant on the merged groups
by subtracting the difference of its values on $i,j$ times the
indicator of $i$. The coefficient is unique. Iterating leaves just
a constant. Finally the tree ratios telescope to $1/\tau_*$, and
each index $\lceil q/32\rceil$ occurs at most 32 times. Taking
logarithms gives \eqref{eq:anchorcost}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:anchor}]
Use the selected $S$ and retain the variables $X_i/d_i$ for $i\in R$.
For the other $s-1$ variables take sums of coordinates of $X$ over
the cuts of Lemma~\ref{lem:anchorcuts}. Write $Y$ for the resulting
vector of $n-1$ variables. Then
\begin{equation}\label{eq:anchorvolume}
          \det(3\Cov Y)
          =\I(Z)\,\frac{\tau^2}{(\prod_{i\in R}d_i)^2}
          =\I(Z)\,\tau_*^2\det(H_{RR})^2 .
\end{equation}
To check the first identity, omit one coordinate of $X$ indexed by
a fixed anchor $o$ and use \eqref{eq:normalization}. In the cut
rows subtract the indicator value at $o$ from every entry, which
does not change the linear forms since $\sum_i X_i=0$. The submatrix
of these rows on $S\setminus\{o\}$ has determinant of magnitude one
by the integer basis property. The other variables are simply
rescaled. For the second identity, the cofactor of $L$ at $o$
equals $\det(L_{RR})\tau_*$ by the Schur complement.

The variable for cut $j$ takes values in $[-c_j,c_j]$, so its
variance is at most $c_j^2$. On the $R$ block, the sum of logarithms
of three times the individual variances is at most $-B+s$ by
$\log v\le v-1$ and $b_i\le1$. Hadamard's inequality in
\eqref{eq:anchorvolume} gives
\[
 \log\I(Z)\le -B+s+(s-1)\log3+
        2\log\frac{\prod_j c_j}{\tau_*}-2\log\det H_{RR}.
\]
Using \eqref{eq:anchorcost}, \eqref{eq:anchorDirichlet} and
$s\le p=o(B)$, we obtain
\[
                 \log\I(Z)\le -B+2\sum_{a=2}^m R_a/a+o(B).
\]
Since $2\sum_{a=2}^m R_a/a\le U$, the margin in
\eqref{eq:anchorglobal} is at least $\eta B/(1+\eta)$.
This proves the theorem by \eqref{eq:anchorcount}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
In the weighted case apply Theorem~\ref{thm:anchor} with
$b=1/2$ and $\eta=\epsilon^2/10$, using both bounds in
Proposition~\ref{prop:walk}. Since
$m\sim\epsilon^2/(1000\sqrt\mu)$ this proves \eqref{eq:main}.
The sequential conclusion gives constants uniform for fixed
$\epsilon$, since otherwise there would be a violating sequence
with $\mu\to0$ and $\sqrt\mu\log\I(Z)$ having nonnegative lower
limit. In the simple unweighted case prune leaves as at the end of
Section~\ref{sec:walk}. Apply the weighted case with
$\epsilon=1/2$ on the remaining graph. Its return parameter is
at most $\mu/(1-\mu)^2$, so an absolute change of constants
suffices.
\end{proof}

\section{Addition along a common line}\label{sec:line}

We give a reduction that applies also to bodies beyond graphical
zonotopes. For a body $K$ of dimension $n$ we use
$\I(K)=12^n\det\Cov(U_K)/|K|^2$ in any linear coordinates on its
span, with value one for a point. Here $U_K$ denotes uniform
probability. Say that a body satisfies the sharp bound if
$\I(K)\le1$ with equality only for a parallelepiped.

\begin{theorem}\label{thm:line}
Let $V_i\subset E_i\oplus\R e$ be full-dimensional origin-symmetric
convex bodies for $1\le i\le l$, $l\ge2$. Place them in
$(\bigoplus_i E_i)\oplus\R e$ using the same final coordinate.
Write $B_i$ for their projections onto $E_i$ and set
\[
 a_i=\frac{|V_i|}{2|B_i|},\qquad A=\sum_i a_i,\qquad
 K_i=V_i+[-(A-a_i)e,(A-a_i)e],\qquad K=\sum_i V_i ,
\]
using product volumes in these coordinates. For $(X_i,Z_i)$ uniform
on $K_i$ put
\[
 S_i=\frac3{A^2}\min_{u\in E_i^*}\E(Z_i-u(X_i))^2 .
\]
Then $S_i\ge1$ and
\begin{equation}\label{eq:line}
 \I(K)=\frac{1+\sum_i(S_i-1)}{\prod_i S_i}\prod_i\I(K_i)
               \le \prod_i\I(K_i).
\end{equation}
The inequality is strict exactly when at least two of the $V_i$
fail to be prisms along $e$ up to shear. If all $K_i$ satisfy the
sharp bound, then so does $K$.
\end{theorem}

\begin{proof}
The fiber of $V_i$ at $x_i\in B_i$ has midpoint $m_i(x_i)$ and
half-length $f_i(x_i)$. By symmetry $f_i$ is even and $m_i$ odd.
Write $U$ for uniform expectation on $\prod_i B_i$. Since $Uf_i=a_i$,
the functions
\[
 R_i=1+(f_i-a_i)/A,\qquad R=1+\sum_i(R_i-1)
\]
all have mean one. The half-lengths of $K_i$ and $K$ are $AR_i$ and
$AR$, with midpoints $m_i$ and $\sum_i m_i$ respectively.
Consequently $|K|=2A\prod_i |B_i|$ and $|K_i|=2A|B_i|$.
Under uniform probability on $K$ the joint base density relative
to $U$ is $R$. Each base law separately is that of $X_i$ and
cross-covariances between distinct bases vanish by separate sign
symmetry.

The mean squared error of predicting the vertical coordinate on
$K$ by $\sum_i u_i(x_i)$, multiplied by $3/A^2$, equals
\begin{align*}
 &UR^3+\frac3{A^2}U\left[R\left(\sum_i(m_i-u_i(x_i))\right)^2\right]\\
 &\qquad=1+\sum_i\left[UR_i^3-1+
                 \frac3{A^2}U[R_i(m_i-u_i(x_i))^2]\right].
\end{align*}
All mixed terms in the cubic expansion around one vanish by
independence and centering. In the second term the mixed products
vanish by oddness and each square uses its own marginal density.
The minimum is therefore $1+\sum_i(S_i-1)$. Also
$S_i\ge UR_i^3\ge1$ by Jensen, with equality throughout exactly for
constant $f_i$ and linear $m_i$ almost everywhere. These properties
extend to the interior by continuity and yield the prism by closure.

Set $h_i=\dim E_i$ and
$D_i=12^{h_i}\det\Cov(X_i)/|B_i|^2$. Schur complementation gives
\[
 \I(K_i)=D_i S_i,\qquad
 \I(K)=\left(\prod_i D_i\right)\left(1+\sum_i(S_i-1)\right).
\]
This proves \eqref{eq:line} and the strictness claim.
If all $K_i$ satisfy the sharp bound, equality for $K$ requires
each $K_i$ to be a parallelepiped. Since each contains a positive
segment along $e$ as a Minkowski summand, it then has an edge along
$e$. Indeed the inverse face over an exposed vertex of the projected
polytope is a segment of length at least $2(A-a_i)$. A
parallelepiped is a prism along each edge after a shear. Removing
the segment summand shows each $V_i$ is likewise a prism with
parallelepiped base. The simultaneous shear makes $K$ a product of
these bases and an interval.
\end{proof}

In particular a zonotope whose generators separate into two lists
spanning spaces that meet in a line inherits the sharp bound from
the two lists augmented by one generator each on that line. The
generator has half-length equal to the mean half-length of the
fibers of the opposite summand.

\begin{corollary}\label{cor:cut}
Suppose that $G$ is a positively weighted connected graph covered by
$l\ge2$ connected subgraphs $G_i$ with disjoint edge sets such that
any two meet in exactly the same two vertices $s,t$.
Set
\[
 a_i=\tau(G_i)/\tau(G_i/st),
\]
where $G_i/st$ identifies $s,t$ and discards loops. Write $G_i^+$
for $G_i$ augmented by an edge $st$ of weight $\sum_{j\ne i}a_j$.
Then
\[
                   \I(Z(G))\le\prod_i\I(Z(G_i^+)).
\]
The inequality is strict if two different sides each contain
a simple path from $s$ to $t$ of length at least two.
\end{corollary}

\begin{proof}
Take $V_i=Z(G_i)$ and $e=e_s-e_t$ in Theorem~\ref{thm:line}.
The zero-sum spaces of the sides form a direct sum modulo this
line, as seen by restricting to vertices outside $s,t$.
The stated $a_i$ is precisely the mean half-length in units of $e$.
Indeed adding a segment of half-length $b$ multiplies volume by
$1+b/a_i$ by \eqref{eq:normalization} and sorting trees according
to whether they contain that edge. On the other hand, integration
of fiber lengths gives the same formula with the mean half-length
in the denominator.

A functional with equal values at $s,t$ and distinct values
elsewhere, all different from this common value, exposes a fiber
of length twice the total direct edge weight between $s,t$ on
that side. The central fiber is strictly longer if there is a path
as in the statement, since a common positive amount can be sent
along each edge of the path. This excludes a prism, so the
strictness assertion follows from \eqref{eq:line}.
\end{proof}

For example, suppress a vertex of degree two with distinct neighbors
$s,t$ and incident weights $a,b$, assuming its deletion leaves a
connected graph. The two-edge path has mean half-length
$c=ab/(a+b)$. Write $Z'$ for the zonotope of the remaining graph
with an added edge $st$ of weight $c$. If $q$ is the mean
half-length in units of $e_s-e_t$ on the remaining graph before augmentation, put
$p=q/(q+c)$, $x=b/(a+b)$ and $y=1-x$. Then
\begin{equation}\label{eq:series}
                 \I(Z(G))\le(1-2xy(1-p)p^2)\I(Z')<\I(Z') .
\end{equation}
Indeed the other augmented side is a triangle of weights $a,b,q$.
Their omission probabilities are $px,py,1-p$ respectively.
By \eqref{eq:theta} the three conductances are
$a^2(1+2px),b^2(1+2py),q^2(3-2p)$. The sum of their pairwise
products divided by $(ab+(a+b)q)^2$ simplifies to the displayed
factor. The strict comparison with $\I(Z')$ follows from
$x,y>0$ and $0<p<1$. The first inequality can be an equality.
For the unit triangle $x=y=1/2$, $p=2/3$, $\I(Z')=1$ and the
calculation gives $\I(Z(G))=25/27$, exactly the multiplier.

At a cut vertex the incident pieces contribute a direct product up
to linear equivalence, so the normalized determinant multiplies.
In particular the sharp bound holds for all weighted graphs
reducible to trees by series and parallel reductions, with equality
only for trees after simplification. Indeed degree-two suppression
in the disconnected deletion case merely removes an interval
factor. With connected deletion, \eqref{eq:series} puts the value
of the original graph strictly below that of the reduced graph.
For a two-vertex
cut in a graph without a cut vertex, each component off $s,t$ has
neighbors at both vertices. Group these components into two
nonempty classes, retain the incident edges, and assign any direct
edges to one side. Corollary~\ref{cor:cut} is strict and both
augmented graphs are smaller. Thus a minimal failure among all
positively weighted graphs, after simplification, must be
three-vertex-connected on at least four vertices.

\section{Complete multipartite graphs}\label{sec:parts}

\begin{theorem}\label{thm:parts}
For every complete multipartite graph with at least two nonempty
parts and all edge weights one, $\I(Z)\le1$, with equality precisely
for stars, including a single edge.
\end{theorem}

We prove the bipartite case by hand. For three or more parts we
also use a finite rational calculation specified below. We retain
the full diagonal normalization factor in the covariance estimate.

Throughout this section index the parts by $1,\ldots,s$, with
sizes $p_1\ge\cdots\ge p_s\ge1$. Locally let $d_i=n-p_i$ denote
the common degree in part $i$. Put $d=d_1$, $y=d/n$ and
$u_i=p_i/n$. Let $B$ still be the sum of the vertex deficits
$1-C_{vv}/d_i^2$ for $v$ in part $i$. Put
\[
    H_0=\frac{\prod_i d_i^2}{n^{2s-4}\sum_i p_i d_i^2}
       =\frac{n\prod_i(1-u_i)^2}{\sum_i u_i(1-u_i)^2}.
\]
The Laplacian is block diagonal with blocks
$d_i I+\mathbf1\mathbf1^\top$, minus the full all-ones matrix.
Thus its eigenvalues are $d_i$ on the within-part zero-sum spaces,
$n$ on the part constants of total sum zero and zero on constants.
This gives $\tau=n^{s-2}\prod_i d_i^{p_i-1}$.
By \eqref{eq:normalization}, dividing each row and column of $C$
by its vertex degree gives a matrix of rank $n-1$ with sum of
principal cofactors $\I(Z)/H_0$ and trace $n-B$. Apply
$\log x\le x-1$ to its positive eigenvalues to obtain
\begin{equation}\label{eq:partslog}
               \log\I(Z)\le1+\log H_0-B .
\end{equation}

\subsection*{Two parts}

Let the sizes be $p,q$. Stars give parallelepipeds. Otherwise
$p,q\ge2$ and $h=H_0=pq/(p+q)\ge1$. With falling factorial notation,
\begin{equation}\label{eq:bip}
 B=\sum_{l=1}^{\min(p,q)}
          \frac{(p)_l(q)_l}{(pq)^l}\left(2-\frac l h\right).
\end{equation}
Indeed by \eqref{eq:vertex} the sum of the deficits on the $p$
side is the expected number of its vertices on the tree path
between two independent uniform vertices on the $q$ side.
First fix distinct endpoints. There are $(p)_l(q-2)_{l-1}$
paths of length $2l$ between them. For any specified path using
$a,b$ vertices on the two sides the number of extensions to a
spanning tree is
\[
        q^{p-a}p^{q-b}\left(1-\frac{(p-a)(q-b)}{pq}\right).
\]
This follows from Lemma~\ref{lem:root} since the complementary
Laplacian block has diagonal blocks $qI,pI$ and off-diagonal
blocks of minus ones. With $a=l$, $b=l+1$ the probability of
length $2l$ is therefore
\[
 H_l[1-(1-l/p)(1-(l+1)/q)]=H_l-H_{l+1},\qquad
 H_l=\frac{(p)_l(q-2)_{l-1}}{p^l q^{l-1}} .
\]
Here $H_1=1$ and the tails vanish past the last admissible length.
For independent endpoints multiply the tail by $1-1/q$,
obtaining $(p)_l(q)_l(1-l/q)/(pq)^l$. Sum the tails and add
the formula with $p,q$ interchanged to get \eqref{eq:bip}.

If $1<h\le9$, put $u=1-1/h$. The first two terms give
$B\ge1+u+2u^2>1-\log(1-u)$. Indeed
$[-\log(1-u)-u]/u^2$ increases by the power series and is less
than two at $8/9$ since $\log 9<9/4$ by the exponential series.
For $h\ge9$ put $m=\lfloor\sqrt h\rfloor\ge3$. Through $l=m$
the falling factorial ratio is at least $1-l(l-1)/(2h)$ by
the product bound for factors in $[0,1]$. Thus
\[
  B\ge(2-1/m)\left(m-\frac{m^3-m}{6h}\right)
    \ge\frac56(2m-1)>1+2\log(m+1)>1+\log h .
\]
The strict comparison holds at three and persists by
differentiation. Apply \eqref{eq:partslog}. For $h=1$ the graph
is the four-cycle. Its omission probabilities are $1/4$ and
it has no theta. Hence $C=(3/2)L$ by \eqref{eq:theta}, and
$\I(Z)=27/32$ from the nonzero eigenvalues $2,2,4$ of $L$.

\subsection*{A marked walk formula}

Assume $s\ge3$, so $d\ge2$. We first note
\begin{equation}\label{eq:Hbound}
                            H_0\le d e^{-y}.
\end{equation}
Put $x=\sum_{i>1}u_i^2/y\le\min(y,1-y)$. Jensen's inequality
in the denominator of $H_0$ and $\log(1-u)\le-u-u^2/2$ give
\[
       H_0/d\le\frac{\exp(-2y-yx)}{y(1-y)+(1-x)^2}.
\]
The right side is increasing in $x$ since $x\le1/2$ gives
$2(1-x)\ge y(1-y)+(1-x)^2$. For $y\le1/2$ substitute $x=y$ and
use $-\log(1-y)\le y+y^2$. Otherwise substitute $x=1-y$ and
use $-\log y\le2y-y^2$, true at $1/2$ and thereafter by
monotonicity. This proves \eqref{eq:Hbound}.

Consider rooted closed walks of length $r\ge2$ whose first $r$
vertices are distinct. Include a single edge traversed twice.
Let $c_i$ count the vertices in part $i$ and let $t$ be the
starting part. Then
\begin{equation}\label{eq:marked}
 B=\sum_{\text{walks}}
 \left(\prod_i d_i^{-c_i}\right)
 \sum_{j\ne t}\frac{p_j-c_j}{d_t}
            \prod_{i\notin\{t,j\}}(1-c_i/n).
\end{equation}
As in Section~\ref{sec:walk}, prescribe the tree path from the
starting vertex $v$ to the first sampled neighbor, then return
to $v$ along the closing edge. By Lemma~\ref{lem:root} the
probability of the path is the complementary principal Laplacian
minor divided by $\tau$. Put $Z_0=1-\sum_i(p_i-c_i)/(n-c_i)$.
The block diagonal representation of $L$ and the determinant
lemma give the probability
$n^2 Z_0\prod_i (1-c_i/n)d_i^{-c_i}$, since the blocks now
have sizes $p_i-c_i$. In particular $Z_0>0$.

The second sampled neighbor must reach root $v$ in the forest.
For the harmonic function of Lemma~\ref{lem:root}, write $S$
for the sum of its values. The harmonic equation gives the value
$(S-\mathbf1_{i=t})/(n-c_i)$ at any nonroot of part $i$.
Summing shows $SZ_0=d_t/(n-c_t)$. Thus the conditional success
probability is
$S\sum_{j\ne t}(p_j-c_j)/(d_t(n-c_j))$.
Multiply by the path probability and $1/d_t$ for choosing the
first neighbor. This gives \eqref{eq:marked}.

\subsection*{Two lower bounds}

For $r\ge4$ put $a_r=r(r-2)/(2d)$ and set $a_2=a_3=0$.
For $2\le m\le d$ we have
\begin{equation}\label{eq:partswalk}
 B\ge W_m(d,y)=\sum_{r=2}^m
       (1-(r-1)/d)(1-(r-1)y/d)(1-a_r).
\end{equation}
The factor following the walk probability in \eqref{eq:marked}
is at least $(1-(r-1)/d)(1-(r-1)/n)$, by the product bound
and $c_t\ge1$. The adjacency matrix is the all-ones matrix minus
positive semidefinite diagonal blocks of ones. Thus $Q$ has
only one positive eigenvalue, one. The others have absolute
values summing to one by the zero trace. It follows by alternating
geometric sums that every partial sum of $R_2,R_3,\ldots$ exceeds
or equals the number of terms, with excess at most one.
The mass at length $r$ having a repeated vertex is at most
\[
 \frac r2\sum_{a=2}^{r-2}\sum_v(P^a)_{vv}(P^{r-a})_{vv}
       \le\frac r{2d}\sum_{a=2}^{r-2} R_a\le a_r .
\]
Here we count unordered collisions cyclically and use the
last-step bound $1/d$. Summation by parts against the
nonincreasing nonnegative weights $(1-(r-1)/d)(1-(r-1)y/d)$
now gives \eqref{eq:partswalk}.

For a second bound retain only walks alternating between the
largest part and its complement. Then
\begin{equation}\label{eq:partsalt}
 \begin{aligned}
 B&\ge A(d,y)\\
 &=\sum_{l=1}^d(1-ly/d)\left(1-l/d+(1-y-ly/d)_+\right)
           \prod_{j=0}^{l-1}(1-y-jy/d)_+(1-j/d).
 \end{aligned}
\end{equation}
At length $2l$ each choice of starting side gives $(p_1)_l(d)_l$
walks, with probabilities at least $(dn)^{-l}$. For a start
in part one the last factor of \eqref{eq:marked} is at least
$(1-l/d)(1-l/n)$. For other starts retain just $j=1$ to obtain
at least $(p_1-l)(1-l/n)/n$ when $l\le p_1$. The bound is
nonincreasing in $y$.

\subsection*{A short polynomial computation}

Let $B_3$ retain walks in \eqref{eq:marked} with at most three
visits per part before returning. Put
\[
 Q_0(z)=1,\quad Q_c(z)=\sum_{j=1}^c
       (-1)^{c-j}\binom{c-1}{j-1}\frac{z^j}{j!},\qquad
 w_{ic}=(p_i)_c/d_i^c .
\]
With $m_i=\min(3,p_i)$ form the polynomial
\[
 F=\prod_i\left[\sum_{c=0}^{m_i} w_{ic}Q_c(z)
       \left(1-\frac cn+a\frac c{d_i}+b(p_i-c)\right)\right].
\]
Discard powers of $a$ or $b$ above one. Then
\begin{equation}\label{eq:partsmarks}
 B_3=\sum_{j\ge1}(j-1)![abz^j]F
      -\sum_i\sum_{c=1}^{m_i}(-1)^{c-1} w_{ic}.
\end{equation}
To see this let $M_{ij}=t_i\mathbf1_{i\ne j}$. The generating
function of rooted cyclic words of parts with adjacent letters
distinct, weighted by reciprocal length, is
\[
 \sum_{r\ge1}\tr(M^r)/r=-\log\det(I-M)
 =-\sum_i\log(1+t_i)-\log\left(1-\sum_i\frac{t_i}{1+t_i}\right).
\]
This formal identity follows by differentiation after scaling
all variables together, then the determinant lemma. For each word
assign distinct vertices in order. Incorporating walk probabilities
gives the factors $w_{ic_i}$. Sum over all choices of starting
position by cyclic rotation. The mark $a$ selects the starting part
$t$ with multiplicity $c_t$, and $b$ selects $j$ as in
\eqref{eq:marked}. The reciprocal length compensates the rotations,
including for periodic part patterns. Indeed if $N$ rooted words
have fixed counts and $N_t$ start in part $t$, then $rN_t=c_t N$
by counting choices of a marked occurrence and rotating it to the front.

For the last logarithm use the coefficients of
$\prod_i\exp(z t_i/(1+t_i))$ multiplied by $(j-1)!$ in degree $j$
of $z$. The coefficient of $t_i^c$ in the individual factor is
$Q_c$. For the first logarithms only one part $i$ occurs, and
the marks contribute $c\sum_{j\ne i}p_j/d_i=c$. This gives the
subtraction in \eqref{eq:partsmarks}.

\begin{proof}[Conclusion of the proof of Theorem~\ref{thm:parts}]
For $d\ge100$ take $m=\lfloor\sqrt d\rfloor$. Since
$\sum_{r=2}^m r(r-2)\le(m-1)m^2/3$ and $1-a_r\ge0$,
\eqref{eq:partswalk} gives
\[
 B\ge(1-1/m)^2(5/6)(m-1)>1+2\log(m+1)>1+\log d .
\]
The strict comparison holds at ten by $\log 11<5/2$ and persists by
differentiation. Use \eqref{eq:partslog} and \eqref{eq:Hbound}.

For completeness here are full instructions to reproduce the
remaining finite checks. All comparisons are rational. Put
$P_{15}(x)=\sum_{j=0}^{15}x^j/j!\le e^x$ for all real $x$ by Taylor's theorem
with remainder of even order sixteen.
\begin{enumerate}
\item For $32\le d\le99$ take $m=9$ through $47$ and $11$ thereafter.
At both $y=0,1$ the test $P_{15}(W_m-1+y)>d$ passes. Since
$W_m-1+y$ is affine in $y$, this implies $W_m-1+y>\log d$
throughout. For $2\le d\le31$, $P_{15}(A(d,1/20)-1)>d$ passes,
giving strictness for $n\ge20d$ by monotonicity.
\item Loop over $2\le d\le31$, $d+1\le n<20d$, putting $y=d/n$.
Of the $9\,375$ pairs, $7\,412$ pass $P_{15}(A(d,y)-1+y)>d$.
Of the rest, $477$ pass $P_{15}(W-1+y)>d$, where
$W=\max_{2\le m\le\min(9,d)} W_m(d,y)$.
\item For every remaining pair prepend $n-d$ to every nonincreasing
partition of $d$ with largest part at most $n-d$. Skip the $1\,221$
bipartite lists, already proved. Of the others $1\,061\,902$
pass $P_{15}(W-1)>H_0$. All remaining $159\,692$ lists pass
$P_{15}(B_3-1)>H_0$ using \eqref{eq:partsmarks}.
\end{enumerate}
In each case $B>1+\log H_0$, completing the proof.
\end{proof}

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author assumes full responsibility for the correctness of this manuscript.

\end{document}